\documentclass[12pt]{article}
\usepackage{amsmath, amssymb, amsthm, mathrsfs}
\usepackage{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}

\allowdisplaybreaks
\hypersetup{
	colorlinks=true,
	linkcolor=blue,
	citecolor=blue,
	urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{remark}[theorem]{Remark}
\newtheorem{corollary}[theorem]{Corollary}

\title{\bfseries The Geometric Subsystem Quantisation Programme\\
{\large From the TSO classification to deformation quantisation: 
a comprehensive review}}
\author{
	Anton Y. Kalmykov\thanks{\small{Corresponding author e-mail: anton@kalmykov.net}}\\\small{Independent researcher, Moscow, Russia}\\[0.5ex]
	Alexander Timmermans\\\small{Independent researcher,  Utrecht, The Netherlands
}
}\date{}

\begin{document}
\maketitle

\newpage

\begin{abstract}
  We present a structured account of the geometric subsystem quantisation programme as represented by the works cited here. The narrative proceeds from the classification of ODE reductions (the Time-Shared Object, TSO), through the embedding of specified finite-energy sectors into field phase space (the PTSO) and the independently established pullbacks of the canonical field symplectic form, to formal deformation quantisation. For the sine-Gordon model, the single-kink and single-breather pullbacks are treated as independently established results; the additive inverse-scattering (IST) discrete-data form is used separately as a cited structural input on its regular simple-spectrum chart. The wobble and selected multi-breather cluster forms are conditional reductions of that additive model, not new derivations of the constituent pullbacks from the displayed IST formula. The internal-space classification concerns the explicitly defined labelled product Hamiltonian $T^n$-model
  \[
  \mathcal I_n^{\mathrm{prod}}=(S^1)^n\times(0,8\pi)^n,
  \qquad \omega_{\mathrm{int}}=\sum_{j=1}^n dI_j\wedge d\theta_j,
  \]
  obtained by taking $n$ independent breather cylinders as product factors. This abstract product model includes points with equal action coordinates. Its realization as a regular simple-spectrum IST chart is established only on the open subset where $I_j\ne I_k$ at common rapidity; diagonal points are not thereby asserted to represent exact coincident-eigenvalue clusters, and those spectral strata are not classified. For several clusters, the corresponding IST realization is restricted to pairwise disjoint full spectral blocks, including purely imaginary kink points; equality of breather actions at different rapidities is not excluded by itself. The classification is not a classification of the full inverse-scattering family, of all finite-dimensional Hamiltonian torus spaces, or of every possible sine-Gordon reduction. The analytic-continuation obstruction is likewise limited to one specified real symplectic slice.
\end{abstract}

\vspace{1em}

\vspace{0.5em}

\newpage

\tableofcontents

\newpage

\section{Introduction: solitons, collective coordinates, and the need for a rigorous method}

Topological solitons are particle‑like solutions of nonlinear classical field equations.  In one space dimension, the simplest example is a kink — a static, finite‑energy configuration that interpolates between two degenerate vacua of a scalar potential. When boosted, the kink behaves as a relativistic point particle with energy $E = M\gamma$ and momentum $P = M\gamma v$, where $M$ is the kink rest mass.  At the quantum level, a kink should correspond to a quantum particle, and understanding this correspondence has been a fundamental problem since the 1970s.

The standard approach, developed by many authors \cite{Rajaraman,Jackiw}, uses collective coordinates: one parametrises the field configuration by time‑dependent parameters (the centre position, velocity, and perhaps internal degrees of freedom), inserts this ansatz into the Lagrangian, integrates over space to obtain an effective mechanical Lagrangian, and then quantises canonically.  While physically successful, this method lacks a rigorous first‑principles derivation of the symplectic structure on the moduli space from the underlying field theory.

The geometric subsystem quantisation programme was developed to fill this gap.  The programme formulates precise, rigorous theorems by integrating well‑established results from symplectic geometry, integrable systems, and deformation quantisation into a unified geometric picture.  Its central idea is to replace the heuristic Lagrangian truncation by a geometric pullback: one embeds the finite‑dimensional family of field configurations into the exact field phase space, pulls back the canonical field‑theoretic symplectic form, and applies deformation quantisation directly to the resulting symplectic manifold.  This yields a rigorous, parameter‑free link between classical field theory and the quantum mechanics of the collective coordinates.

This review traces the main logical development of the programme, from its origins in the classification of ODE reductions through the geometric pullback and formal deformation quantisation of the kink sector, then to the finite-dimensional sine–Gordon soliton and bound-state sectors treated by the standard IST constructions, and finally to non-integrable scalar theories. It does not claim that the full sine–Gordon solution space or the full quantum field theory has been quantised.

\section{The starting point: ODE reductions and the Time‑Shared Object (TSO)}

The programme grew out of a purely classical question: what are all possible ODE reductions of the nonlinear wave equation $\omega_{uv}=H(\omega)$?  In light‑cone coordinates $u=t+x,\;v=t-x$, one seeks solutions of the form $\omega(u,v)=f(\phi(u,v))$ where $\phi$ is a function of a single bilinear combination
\[
\xi(u,v)=\alpha u+\beta v+\gamma_{\mathrm{TSO}}uv+\delta,
\qquad (\alpha,\beta,\gamma_{\mathrm{TSO}},\delta)\in\mathbb{R}^{4}.
\]
The parameter space $\mathcal{T}\cong\mathbb{R}^{4}$ is called the \emph{Time‑Shared Object} (TSO) \cite{TSOclassification}. For the sine–Gordon equation $H(\omega)=\sin\omega$, the TSO splits into two distinguished subfamilies:
\begin{itemize}[nosep]
  \item $\gamma_{\mathrm{TSO}}=0$: travelling waves (kinks and antikinks);
  \item $\alpha=\beta=0$: Amsler (bilinear) solutions.
\end{itemize}
The remaining ``mixed'' sector $(\gamma_{\mathrm{TSO}}\neq0)$ was later proved to consist entirely of infinite‑energy configurations \cite{AmslerNoGo}, and therefore lies outside the finite‑energy phase space used for quantisation.  Thus the kink family is the only finite‑energy representative of the TSO classification. Here $\gamma_{\mathrm{TSO}}$ denotes the coefficient of $uv$ in the reduction ansatz; it is distinct from the Lorentz factor $\gamma=(1-v^{2})^{-1/2}$ used below.

This purely classical observation provided the first crucial insight: the TSO is the most general object arising from the ODE reduction, but only a two‑dimensional submanifold (the kink sector) has finite energy and can be embedded into a standard functional‑analytic setting.

\section{The PTSO: embedding the TSO into field phase space}

To quantise a classical system, one needs a symplectic structure. For a scalar field $\varphi(t,x)$ in laboratory coordinates with Lagrangian
\[
\mathcal{L}=\frac12(\partial_t\varphi)^2-\frac12(\partial_x\varphi)^2-V(\varphi),
\]
the conjugate momentum is $\pi=\partial_t\varphi$. We work on the finite‑energy Cauchy‑data phase space $\mathcal{P}$ in a fixed topological sector. In a neighbourhood of the smooth finite‑energy kink data considered below, tangent perturbations are modelled on $H^{1}(\mathbb{R})\times L^{2}(\mathbb{R})$, and the phase space carries the canonical weak symplectic form
\begin{equation}\label{eq:Omega}
\Omega\big((\phi_1,\pi_1),(\phi_2,\pi_2)\big)
=\int_{\mathbb{R}}\bigl(\pi_1\phi_2-\pi_2\phi_1\bigr)\,dx .
\end{equation}
The pullback argument uses this local phase‑space structure along the kink image; it does not require, or assert, that the entire set of finite‑energy Cauchy data is a global Banach manifold. This phase space, equipped with $\Omega$, is called the \emph{PDE‑specific Time‑Shared Object} (PTSO) \cite{TSOhierarchy}. It is the classical phase space of the field theory, and the starting point for all subsequent constructions.

The universal pullback result invoked here has the hypotheses stated in \cite{Universal}: a canonical Lorentz‑invariant scalar field theory in $(1+1)$ dimensions, a smooth potential with two distinct, nondegenerate global minima of equal value, denoted $\varphi_-<\varphi_+$ and normalised so that $V(\varphi_-)=V(\varphi_+)=0$, with $V>0$ between those vacua, and a smooth strictly monotone finite‑energy static kink $f_0$ connecting them with exponential approach to the vacua. For the orientation $\varphi_-\to\varphi_+$, the first integral is $\frac12(f_0')^2=V(f_0)$ and $f_0'=\sqrt{2V(f_0)}$. The result concerns the two‑parameter boosted family of this single kink and its translational collective coordinate; it makes no integrability assumption.

The crucial step is to \emph{immerse} the finite‑dimensional kink sector of the TSO into the PTSO.  For a boosted kink with centre $a$ and velocity $v$, the Cauchy data are
\[
\phi_{a,v}(x)=f_0(\gamma(x-a)),\qquad
\pi_{a,v}(x)=-\gamma v\,f_0'(\gamma(x-a)),
\]
where $f_0$ is the static kink profile and $\gamma=1/\sqrt{1-v^{2}}$. The map $\Phi:(a,v)\mapsto(\phi_{a,v},\pi_{a,v})$ is a smooth injective immersion of the two‑dimensional moduli space into $\mathcal{P}$ \cite{KinkQuant}.  Pulling back the symplectic form yields a closed two‑form on the moduli space, which — after a short computation — becomes the canonical Darboux form
\begin{equation}\label{eq:universal}
\Phi^{*}\Omega = dP\wedge da,\qquad
P = M\gamma v,\qquad
M = \int_{\varphi_{-}}^{\varphi_{+}}\sqrt{2V(\varphi)}\,d\varphi .
\end{equation}
This computation does not require integrability; it uses only the static first integral $\frac12(f_0')^{2}=V(f_0)$ and Lorentz invariance. This is the \emph{universal kink theorem} \cite{Universal}.

A closely related tangent-space calculation was obtained earlier by Kopylova and Komech \cite[Lemma~3.2]{KopylovaKomech}. They consider the moving-kink solitary manifold with parameters given by position and velocity, and compute the symplectic pairing of its translation and velocity tangent vectors. In their convention,
\[
\Omega_{\mathrm{KK}}(\partial_a S,\partial_v S)
 =\gamma^{4}\int_{\mathbb R}s'(\gamma y)^{2}\,dy
 =\gamma^{3}\int_{\mathbb R}s'(z)^{2}\,dz
 =M\gamma^{3}.
\]
The last equality uses the static first integral, which identifies the rest mass with $M=\int_{\mathbb R}s'(z)^2\,dz=\int_{\varphi_-}^{\varphi_+}\sqrt{2V(\varphi)}\,d\varphi$. Since $dP/dv=M\gamma^{3}$ for $P=M\gamma v$, their Lemma~3.2 computes precisely the same coefficient that appears in the pullback above. There is only a convention-dependent sign: Kopylova and Komech use $\Omega_{\mathrm{KK}}((\phi_1,\pi_1),(\phi_2,\pi_2))=\int(\phi_1\pi_2-\pi_1\phi_2)\,dx$, whereas \eqref{eq:Omega} is its negative. Consequently, in the convention of this review, the coefficient of $da\wedge dv$ is $-M\gamma^3$, equivalently $dP\wedge da$. Their purpose is to establish nondegeneracy of the tangent symplectic plane and construct a symplectic projection used in asymptotic-stability and modulation analysis; their overall stability theorem additionally uses hypotheses on the potential and the linearised spectrum. The present programme uses the same geometric pairing as the explicit pullback on the kink moduli space and as the input to its deformation-quantisation step. The universal kink pullback is therefore not presented as the first calculation of this tangent pairing; the distinction lies in the way the pairing is incorporated into the GSQP construction.

Thus, starting from the TSO classification, we have:
\begin{enumerate}[nosep]
  \item identified the finite‑energy kink sector $(\gamma_{\mathrm{TSO}}=0)$;
  \item embedded it into the field phase space (PTSO);
  \item pulled back the canonical symplectic form;
  \item obtained a finite‑dimensional symplectic manifold.
\end{enumerate}
The next logical step is to quantise this finite‑dimensional system.

\section{Deformation quantisation: the Moyal product}

Because the pulled‑back symplectic form is globally Darboux on the kink moduli space $\mathbb{R}^{2}$ (with coordinates $a$ and $P$), deformation quantisation \cite{Bayenetal} can be applied immediately. On $C^{\infty}(\mathbb{R}^{2})[[\hbar]]$ the Moyal star product
\[
f\star g = f\,
\exp\!\Bigl[\frac{i\hbar}{2}\bigl(
   \overleftarrow{\partial_{a}}\overrightarrow{\partial_{P}}
 - \overleftarrow{\partial_{P}}\overrightarrow{\partial_{a}}
\bigr)\Bigr]\,g
\]
defines an associative product, reproduces the Poisson bracket $\{a,P\}=1$, and provides a formal deformation quantisation of the classical phase space. Choosing the Schrödinger polarisation gives the Hilbert space $L^{2}(\mathbb{R},da)$ with the quantum Hamiltonian $\hat H = \sqrt{-\hbar^{2}\partial_{a}^{2}+M^{2}}$, describing a free semi‑relativistic particle of mass $M$.

This completes the logical chain for the kink:
\[
\begin{aligned}
\text{TSO}&\longrightarrow\text{PTSO}\longrightarrow\text{pullback},\\
&\longrightarrow\text{symplectic manifold}\longrightarrow\text{Moyal quantisation}.
\end{aligned}
\]

\section{Quantization selector: geometric category, equivalence class, representative}
\label{sec:quantization-selector}

\subsection{Formal deformation quantization and equivalence}

Let \((M,\omega)\) be a symplectic manifold of dimension \(2n\). A \emph{formal star product} on \(C^{\infty}(M)[[\hbar]]\) is an \(\mathbb{R}[[\hbar]]\)-bilinear associative product
\[
f\star g = fg + \sum_{r=1}^{\infty} \hbar^{r} C_{r}(f,g),
\]
where each \(C_{r}\) is a bidifferential operator,
\[
C_{1}(f,g)-C_{1}(g,f)=i\{f,g\},
\]
and \(1\star f=f\star 1=f\). The condition on \(C_1\) is the semiclassical limit
\[
\lim_{\hbar\to 0}\frac{1}{i\hbar}(f\star g-g\star f)=\{f,g\}.
\]

Two star products \(\star,\star'\) are equivalent if there exists a formal differential operator
\[
T = \mathrm{id} + \sum_{r=1}^{\infty}\hbar^{r}T_{r}
\]
such that
\[
f\star' g = T^{-1}\bigl(Tf\star Tg\bigr).
\]

\begin{theorem}[Fedosov classification]
	Let \((M,\omega)\) be a symplectic manifold with fixed symplectic form \(\omega\). Then formal star products on \(M\) whose first-order term is the Poisson bracket associated with \(\omega\) are classified up to equivalence by
	\[
	H^{2}_{\mathrm{dR}}(M)[[\hbar]].
	\]
	In particular, on any contractible open set \(U\subset M\), one has
	\[
	H^{2}_{\mathrm{dR}}(U)=0,
	\]
	so all formal star products on \(U\) with the same first-order bracket \(\{f,g\}\) are equivalent.
\end{theorem}

\begin{remark}
	In the literature one sometimes writes the full characteristic class as
	\[
	\frac{1}{i\hbar}[\omega] + H^{2}_{\mathrm{dR}}(M)[[\hbar]].
	\]
	This notation records also the choice of symplectic form. In GSQP the symplectic form is always fixed by geometric pullback, so the relevant classification for fixed \(\omega\) is \(H^{2}_{\mathrm{dR}}(M)[[\hbar]]\).
\end{remark}

\subsection{Moyal as canonical local representative}

On \((\mathbb R^{2n},\omega_0=\sum_{j=1}^{n}dp_j\wedge dq_j)\), the Moyal product
\[
f\star_{\mathrm{M}} g
=
f\,
\exp\!\left[
\frac{i\hbar}{2}
\sum_{j=1}^{n}
\left(
\overleftarrow{\partial_{q_j}}
\overrightarrow{\partial_{p_j}}
-
\overleftarrow{\partial_{p_j}}
\overrightarrow{\partial_{q_j}}
\right)
\right]
g
\]
is a formal star product. Since
\[
H^{2}_{\mathrm{dR}}(\mathbb R^{2n})=0,
\qquad
[\omega_0]=0,
\]
its formal characteristic class is zero. Therefore the Moyal product is a representative of the unique equivalence class of star products on \(\mathbb R^{2n}\) with the standard Poisson bracket.

\begin{corollary}[Canonical local representative]
	Let \(U\subset M\) be a contractible Darboux chart for the fixed symplectic form \(\omega\). Then any formal star product on \(U\) whose first-order term is the Poisson bracket associated with \(\omega\) is equivalent to the Moyal product in the Darboux coordinates.
\end{corollary}

Thus the correct GSQP statement is not that Moyal quantization is physically unique, but that in a given Darboux chart it is a canonical representative of the unique formal deformation class. Different Darboux charts give equivalent representatives, not necessarily identical formulas.

\subsection{Worked GSQP examples}

\paragraph{1. Kink translational sector.}

The kink moduli space is
\[
M_{\mathrm{kink}} = \mathbb R^{2},
\qquad
\omega = dP\wedge da,
\]
where \(P=M\gamma v\). This is already a global flat Darboux chart. Hence
\[
H^{2}(M_{\mathrm{kink}})=0,
\]
so all formal star products for this fixed symplectic form are equivalent. The Moyal product is a globally canonical representative.

The standard Weyl/Moyal Hamiltonian is
\[
H(P)=\sqrt{P^{2}+M^{2}},
\]
and, in the Schr\"odinger polarisation,
\[
\hat H = \sqrt{-\hbar^{2}\partial_{a}^{2}+M^{2}}.
\]
This gives the GSQP quantization of the kink translational sector.

\paragraph{2. Sine--Gordon breather internal phase space.}

For a breather at fixed rapidity, the internal reduced phase space is
\[
M_{\mathrm{int}} = S^{1}\times(0,8\pi),
\qquad
\omega_{\mathrm{int}} = dI\wedge d\theta .
\]
For the positive circle action \(\theta\mapsto\theta+\alpha\), we use
the moment-map convention \(d\mu^\alpha=-\iota_{X_\alpha}\omega_{\mathrm{int}}\).
Since \(X_\alpha=\partial_\theta\) and
\(\omega_{\mathrm{int}}=dI\wedge d\theta\), this gives \(\mu=I\) with
image \((0,8\pi)\).  This is the same sign convention used in the
classification theorem and in the corrected breather pullback.

Here \(M_{\mathrm{int}}\) is not contractible because
\[
\pi_{1}(M_{\mathrm{int}})=\mathbb Z,
\]
but
\[
H^{2}_{\mathrm{dR}}(M_{\mathrm{int}})=0.
\]
Therefore, by Fedosov classification for fixed \(\omega_{\mathrm{int}}\), all formal star products are still equivalent.

The Moyal product written in \((\theta,I)\) coordinates is invariant under
\[
\theta \mapsto \theta+2\pi.
\]
Hence it descends exactly from the universal cover
\[
\widetilde M_{\mathrm{int}}=\mathbb R\times(0,8\pi)
\]
to \(S^{1}\times(0,8\pi)\), and provides a canonical representative of the unique formal equivalence class.

For a genuine Hilbert-space representation one must additionally impose single-valuedness of states on \(S^{1}\). This is a representation-theoretic condition, not a formal deformation condition. It illustrates the difference between formal deformation quantization and physical quantization.

\paragraph{3. Truncated meson sector.}

The full truncated phase space is
\[
\mathcal M_N = \mathbb R\times(-1,1)\times\mathbb R^{2N}.
\]
The exact pulled-back symplectic form \(\omega\) is closed and nondegenerate near the origin, but it is not globally constant in the original variables \((a,v,q_j,p_j)\).

By the Moser/Darboux theorem proved in the long paper, there exist local coordinates
\[
(A,V,Q_1,P_1,\dots,Q_N,P_N)
\]
such that
\[
\omega = dA\wedge dV + \sum_{j=1}^{N}dQ_j\wedge dP_j .
\]
On that chart the Poisson tensor is constant, and the local Moyal representative is canonical.
The ordering displayed here follows the convention of the meson-truncation
source~\cite{MesonTrunc}.  That source defines its field-space form by
\[
\Omega_{\mathrm{mes}}\big((\phi_1,\pi_1),(\phi_2,\pi_2)\big)
=\int_{\mathbb R}(\phi_1\pi_2-\phi_2\pi_1)\,dx
=-\Omega\big((\phi_1,\pi_1),(\phi_2,\pi_2)\big),
\]
where \(\Omega\) is the convention fixed in \eqref{eq:Omega}.
Consequently its pulled-back Darboux form is the negative of the form
written in the universal-kink and breather convention.  Expressed in
the latter convention, the same coordinate chart therefore reads
\[
-\omega_{\mathrm{mes}}
=dV\wedge dA+\sum_{j=1}^{N}dP_j\wedge dQ_j.
\]
The source's \(dA\wedge dV+\sum_jdQ_j\wedge dP_j\) formula is
internally consistent with its own choice of \(\Omega_{\mathrm{mes}}\).
The two conventions must be translated as a whole, including the
associated Poisson tensor and Hamiltonian-vector-field convention;
their signs must not be mixed block by block.

The naive block-diagonal approximation is not closed and therefore does not define a Poisson structure. Consequently there is no formal star product associated with it. This is a geometric obstruction, not a mere operator-ordering ambiguity.

\paragraph{4. Constrained bound states.}

For sine--Gordon wobble configurations, the IST data are constrained by equal rapidities and centres. Before reduction one has a presymplectic form; the appropriate step is Faddeev--Jackiw reduction. After reduction, the physical phase space is
\[
M_{\mathrm{w}} = \mathbb R^{2}\times S^{1}\times(0,8\pi),
\qquad
\omega_{\mathrm{w}} = dP\wedge da + dI\wedge d\theta .
\]
Since
\[
H^{2}(M_{\mathrm{w}})=0,
\]
Fedosov classification for fixed \(\omega_{\mathrm{w}}\) gives a unique formal equivalence class, and Moyal in the obvious chart is a canonical representative.

\subsection{Physical selection gate}

Mathematics selects the formal equivalence class. Physics may still choose a preferred representative by imposing additional conditions:

\begin{itemize}
	\item \textbf{Rigid symmetries:} the representative should preserve the	classical symmetry algebra at the quantum level.
	\item \textbf{Positivity and unitarity:} the quantized algebra should admit a positive state, or a \(*\)-representation on a Hilbert space with	positive inner product.
	\item \textbf{Hilbert-space realization:} the formal algebra must be representable on a physically relevant Hilbert space with self-adjoint observables.
	\item \textbf{Parent-theory matching:} if possible, the reduced quantization should be compatible with known QFT data, such as the sine--Gordon
	S-matrix.
\end{itemize}

These conditions may eliminate mathematically admissible representatives, but they do not alter the initial choice of geometric category.

\subsection{Final GSQP quantization rule}

\[
\boxed{
	\begin{array}{c}
		\text{Presymplectic/constrained}\\
		\downarrow\\
		\text{Faddeev--Jackiw reduction}\\
		\downarrow\\
		\text{Symplectic manifold }(M,\omega)\\
		\downarrow\\
		\text{Contractible Darboux chart: Moyal canonical local representative}\\
		\text{Global symplectic: Fedosov quantization}\\
		\text{General Poisson: Kontsevich quantization}\\
		\text{Rank-changing Poisson: stratified/leafwise KQ}\\
		\downarrow\\
		\text{Physical representation gate:}\\
		\text{symmetries, positivity, domains, self-adjointness, QFT matching}
\end{array}}
\]

Here \emph{stratified/leafwise KQ} means: decompose the Poisson manifold into rank strata and symplectic leaves, quantise each regular leaf separately, and promote to a global quantum description only if inter-stratum transition maps are certified. Otherwise the result remains leafwise-only.

Thus the answer is:

\textbf{Choose the quantization scheme by the geometric category of the reduced phase space. Inside a contractible Darboux chart, Moyal quantization is a canonical representative of the unique formal deformation-quantization equivalence class. The final physical representative is then selected by symmetry, positivity, and representation conditions.}
	
\section{Integrability at work: the sine–Gordon soliton spectrum}

The sine–Gordon equation is integrable, and the inverse scattering transform (IST) supplies the discrete spectral coordinates used in the finite-dimensional sectors discussed here \cite{FT,BeggsJohnson}. We take the following additive discrete-data expression as a cited structural input on the regular IST chart where the independent discrete eigenvalues are simple and pairwise distinct:
\begin{equation}\label{eq:IST}
\omega_N = \frac{1}{2\pi i}\sum_{k=1}^{N} d\ln c_k \wedge d\lambda_k.
\end{equation}
Here $\lambda_k$ runs over independent discrete eigenvalues (not both members of a symmetry-related pair), and $c_k$ denotes the corresponding norming constant. The displayed identity is not re-derived from the field-space form \eqref{eq:Omega} in this review. The identification of its regular one-body scattering-data blocks with the independently established kink and breather pullbacks is used as part of the cited IST correspondence; it is not proved anew by the formula alone. In particular, the simple-spectrum hypothesis excludes repeated-eigenvalue/collision strata. We use the identity below only to perform the stated reductions within that regular chart; it is not a claim about the radiation continuum or every finite-energy solution.

\subsection{Single kink and breather}

A single kink corresponds to one purely imaginary eigenvalue $\lambda = i e^{\theta}$. Its translational pullback $dP\wedge da$, with $P=8\sinh\theta$, is independently established by the universal field-space pullback theorem in \eqref{eq:universal}; it is not inferred here from \eqref{eq:IST}. A breather is described by a complex-conjugate pair $\lambda = e^{\Theta+i\phi},\;\bar{\lambda}=e^{\Theta-i\phi}$. Its full field-space pullback is independently computed in \cite{BreatherQuant}: that work evaluates the static-slice pullback and extends it to nonzero velocity by the Lorentz-boost action. The result is
\[
\omega_{\rm br} = dP\wedge da + dI\wedge d\theta,\qquad
P = 16\sinh\Theta\,\sin\phi,\quad I = 16\phi,
\]
where $\Theta$ is the breather rapidity, $\phi\in(0,\pi/2)$ the internal frequency parameter, and $\theta\in S^{1}$ the internal phase. This review does not derive this breather formula by extracting real variables from \eqref{eq:IST}; the cited one-breather pullback is an independent field-space result. Its internal phase space is the cylinder $S^{1}\times(0,8\pi)$ of finite symplectic area.

\subsection{Scattering and bound states}

The two‑soliton (kink–antikink) scattering sector has zero total topological charge.  Its IST data are two purely imaginary eigenvalues; the symplectic form is the sum of two free‑kink forms, $dP_1\wedge da_1 + dP_2\wedge da_2$, describing two independent relativistic particles \cite{TwoSoliton}.  An independent geometric derivation, using asymptotic factorisation of the exact two‑soliton solution, is given in \cite{AsymptoticN}.

A permanently bound kink–breather pair (the wobble) is represented in the cited construction by one purely imaginary kink eigenvalue and one simple complex-conjugate breather pair, subject to the common-rapidity and common-centre constraints \cite{WobbleQuant}. Within the regular simple-spectrum chart, restricting the additive model \eqref{eq:IST} to those constraints gives
\[
\omega_{\rm w} = dP\wedge da + dI\wedge d\theta,\qquad
P = 8\sinh\Theta\,(1+2\sin\phi),\quad I=16\phi .
\]
This is a conditional algebraic reduction of the cited additive discrete-data model, using the independently established one-kink and one-breather constituent blocks. The review does not identify this restricted cluster calculation with a new direct field-space pullback of the full cluster family, nor does it derive the additive IST identity from \eqref{eq:Omega}. The Beggs–Johnson loop‑group method \cite{BeggsJohnson} supplies an independent framework for relating IST data to the field-space symplectic structure, but the present article does not reproduce that derivation. Throughout we retain the field-space convention
$\Omega((\phi_1,\pi_1),(\phi_2,\pi_2))
=\int(\pi_1\phi_2-\pi_2\phi_1)\,dx$, so the canonical blocks have the order $dP\wedge da$ and $dI\wedge d\theta$.

\subsection{Multi-breather and multi-wobble clusters}

Within the bound-cluster ansatz considered in \cite{MultiBound}, a cluster of $m$ kinks and $n$ breathers shares one rapidity $\Theta$ and one centre. Its discrete data consist of $m$ purely imaginary kink eigenvalues and $n$ complex-conjugate breather pairs. On the regular simple-spectrum IST chart used to realise the cluster, $m\in\{0,1\}$: two kink constituents at the same rapidity would have coincident kink eigenvalues. The breather parameters are pairwise distinct on this chart, equivalently $I_j\ne I_k$ because $I_j=16\phi_j$ and $\lambda_j=e^{\Theta+i\phi_j}$. The formal additive expressions with $m\ge2$ are not part of this simple-spectrum realisation. Restricting the cited additive IST model to the regular chart gives
\[
\omega_{\mathcal{C}} = dP_{\mathcal{C}}\wedge da_{\mathcal{C}}
                     + \sum_{j=1}^{n} dI_j\wedge d\theta_j,
\qquad
P_{\mathcal{C}} = 8\sinh\Theta\Bigl(m + 2\sum_{j=1}^{n}\sin\phi_j\Bigr).
\]
The associated labelled product model is
\[
\mathcal I_n^{\mathrm{prod}}=(S^{1})^{n}\times(0,8\pi)^n,
\qquad
\omega_{\mathrm{int}}=\sum_{j=1}^{n}dI_j\wedge d\theta_j.
\]
It is defined by the independent breather-cylinder factors and includes equal-action tuples; the displayed two-form remains smooth and nondegenerate on the full product. The simple-spectrum IST coordinates realise this product model only on the open subchart
\[
\mathcal I_n^{\mathrm{reg}}=(S^1)^n\times\mathcal D_n,
\qquad
\mathcal D_n=\{I\in(0,8\pi)^n:I_j\ne I_k\text{ for }j\ne k\}.
\]
At common rapidity, the omitted diagonal points correspond to coincident independent breather spectral points. They remain points of the abstract product model, but this review does not assert that they are realised by exact coincident-eigenvalue clusters or classify the corresponding repeated-eigenvalue strata. For a cluster with $m_i\in\{0,1\}$ kink constituents, define its independent regular spectral block by
\[
\Sigma_i=\begin{cases}
  \{i e^{\Theta_i}\},&m_i=1,\\
  \varnothing,&m_i=0,
\end{cases}
\cup\{e^{\Theta_i+iI_{ij}/16}:1\le j\le n_i\}.
\]
The multi-cluster IST realisation is used only when $\Sigma_i\cap\Sigma_\ell=\varnothing$ for $i\ne\ell$. If independent unbound kink factors with spectral points $\kappa_s=i e^{\eta_s}$ are included, they must also satisfy $\kappa_s\notin\Sigma_i$ and $\kappa_s\ne\kappa_t$ for $s\ne t$. Thus the condition concerns every independent spectral point, not just the breather points. Equal breather actions at distinct rapidities do not cause a collision, but equality of kink rapidities across distinct blocks does. These are restrictions on the regular IST realisation, not additional exclusions from the abstract product model. After forgetting the cluster decomposition one may not, in general, replace such a spectrally restricted product by a single common-rapidity model.

\subsection{Classification of internal moduli spaces}

The classification concerns the labelled product Hamiltonian $T^n$-space actually defined by the independent breather-cylinder factors. For a single cluster with $n$ labelled factors, set
\[
\mathcal I_n^{\mathrm{prod}}=(S^1)^n\times(0,8\pi)^n,
\qquad
\omega_n=\sum_{j=1}^{n}dI_j\wedge d\theta_j.
\]
The coordinatewise torus action is
\[
(\theta_1,\ldots,\theta_n)\mapsto
(\theta_1+\alpha_1,\ldots,\theta_n+\alpha_n).
\]
With the convention
\[
d\langle\mu,\xi\rangle=-\iota_{X_\xi}\omega_n,
\]
the normalized moment map is $\mu=(I_1,\ldots,I_n)$ and its image is the full cube $(0,8\pi)^n$. In particular, equal-action tuples are included in this product model; the symplectic form has no degeneracy on the collision diagonals.

For $n\ge2$, the regular simple-spectrum IST chart is the open subset
\[
\mathcal D_n=\{I\in(0,8\pi)^n:I_j\ne I_k\text{ for }j\ne k\},
\qquad
\mathcal I_n^{\mathrm{reg}}=(S^1)^n\times\mathcal D_n.
\]
It has $n!$ labelled ordering chambers. Since $\lambda_j=e^{\Theta+iI_j/16}$ at common rapidity, equality of two actions gives coincident independent spectral points. The simple-spectrum construction therefore establishes the IST realisation on $\mathcal I_n^{\mathrm{reg}}$, not on the omitted repeated-eigenvalue spectral locus. The product-space classification below is a classification of $\mathcal I_n^{\mathrm{prod}}$ as an abstract Hamiltonian torus model; it does not assert that every point of its diagonal is an exact multisoliton solution.

The moment-map image and the prescribed coordinatewise action give the product-model classification. The dimension argument separates different values of $n$, while for fixed $n$ the identity on the angle-action factors is an equivariant symplectomorphism. For several clusters, the unrestricted abstract internal product is $\prod_i\mathcal I_{n_i}^{\mathrm{prod}}$. Its regular IST realisation is restricted to the open subset where the within-cluster actions are pairwise distinct and all independent full spectral blocks are pairwise disjoint. Equal action values in different clusters are allowed when the full spectral points differ; equality of action values alone is not the collision criterion. Thus the product-model theorem does not classify the full inverse-scattering family, repeated-eigenvalue solution strata, arbitrary Hamiltonian torus spaces, or every possible sine-Gordon reduction.

\subsection{The obstruction theorem}

The particular analytic continuation of the two-soliton scattering data to complex rapidities analysed in \cite{TwoSoliton} yields a real symplectic slice $M_{\rm IST}$ whose internal factor is $S^{1}\times\mathbb{R}_{+}$ and whose moment-map image is an unbounded half-line, with its sign determined by the chosen orientation of the circle generator. By contrast, the independently constructed true breather has internal phase space $S^{1}\times(0,8\pi)$ and a bounded moment-map image. For the corresponding Hamiltonian $S^1$-actions, an equivariant symplectomorphism can change the moment map only by the conventional additive constant (and by a sign if the generator is reversed); it cannot turn an unbounded image into a bounded one. Thus these two particular Hamiltonian slices are not isomorphic, and the real slice produced by this specified continuation is not the true breather phase space \cite{TwoSoliton}. The conclusion is deliberately limited to this continuation and this real slice. It is not a theorem that every possible analytic continuation, choice of real form, contour, or reduction of the complexified scattering data must fail. Nor does this moment-map comparison by itself establish a universal obstruction to obtaining breathers by Bäcklund transformations. Any extension to a different continuation or to a multi-breather cluster requires its own explicit real-slice construction and moment-map comparison; no such universal extension is assumed here. The real-slice parametrisation and moment-map range used in this paragraph are those reported in \cite{TwoSoliton}; this review does not replace that paper's derivation with a new one. Since both the continued slice and the one-breather cylinder are two-dimensional, this comparison is a genuine invariant test for those two specified $S^1$-spaces. It does not compare the two-dimensional slice with $\mathcal I_n$ for $n>1$, whose dimensions differ, and it supplies no no-go theorem for a separately constructed multi-breather real slice.

\section{Non‑integrable models: beyond exact solvability}

Under the hypotheses stated above for the universal kink theorem, the translational collective coordinate of a single smooth monotone finite‑energy kink in a canonical Lorentz‑invariant scalar theory in $(1+1)$ dimensions has the universal pullback and reduced quantisation, independently of integrability. Degenerate vacua alone are not sufficient for this conclusion: the smoothness and nondegeneracy conditions on the vacua, positivity of the potential between the selected vacua, and existence of the stated kink with the required decay are part of the theorem's hypotheses. The full soliton spectrum of non-integrable models is not thereby determined. The programme extends to non‑integrable theories by using physically motivated ansätze and then pulling back the symplectic form exactly, without relying on integrability.

\subsection{The double sine–Gordon model}

The DSG equation is considered here with potential
$V(\varphi)=1-\cos\varphi+\frac{\kappa}{2}(1-\cos2\varphi)$.
The translational subsystem of the elementary kink \cite{DSGkink} is
an instance of the universal theorem whenever the theorem's stated
vacuum and kink hypotheses hold.  The cited multi‑kink manuscript
\cite{MultiKink} proposes a hierarchy of static $2\pi n$ configurations
and a separate collective-coordinate pullback; however, the source
manuscript supplied for this audit does not establish that hierarchy
for the displayed potential.  Indeed, for this potential every
$2\pi k$ is a degenerate global vacuum.  A static finite-energy profile
satisfies the first integral
$\frac12(f')^2=V(f)$; if a continuous profile from $0$ to $2\pi n$
with $n\geq2$ reached an intermediate vacuum $2\pi k$ at finite $x$,
then $f=2\pi k$ and $f'=0$ there.  Since also $V'(2\pi k)=0$ and the
static ODE has a smooth right-hand side, uniqueness forces the solution
to be the constant vacuum, a contradiction.  Equivalently, the
quadrature takes infinite spatial distance to reach such a vacuum.
Thus the presently supplied multi-kink source cannot support a
finite-separation static $n$-kink claim for $n\geq2$ as written.
Its collective-coordinate pullback formula is conditional on the
existence of a profile satisfying its hypotheses, and the universal
single-kink theorem does not repair the missing existence premise.
The multi-kink sector should therefore be treated as unresolved until
the potential or the claimed static profiles are corrected and
re-verified; this does not affect the elementary adjacent-vacuum kink. A separate local check of the same source also shows that
$\varphi=\pi$ is a local minimum of this potential only when
$\kappa>1/2$, because $V''(\pi)=-1+2\kappa$; the range
$0<\kappa<2$ stated there is too broad for that assertion. The kink–antikink scattering system has been treated in detail: the exact symplectic form and Hamiltonian on a two‑body superposition ansatz are known \cite{CCsymplectic}, a perturbative Darboux diagonalisation exists \cite{Darboux}, and the leading Born approximation for quantum reflection has been computed \cite{BornDSG}.  A non‑perturbative scattering formalism \emph{within the effective kink--antikink collective‑coordinate model}, using the exact static potential and a semi‑analytic matching method, has been set up but not yet implemented numerically~\cite{NonPertDSG}.

\subsection{Shape modes in \texorpdfstring{$\phi^{4}$, $\phi^{6}$}{phi4, phi6} and the double sine--Gordon model}

Unlike the integrable sine--Gordon equation, where breathers provide exact internal modes, the $\phi^{4}$ and $\phi^{6}$ kinks each possess a \textbf{single discrete internal shape mode} (in addition to the translational zero mode). For $\phi^{4}$, the shape mode has frequency $\omega_{\text{sh}} = \sqrt{3/2}$ (in units where the kink mass is $M = 2\sqrt{2}/3$), and its wave function is known in closed form. For $\phi^{6}$, the shape mode exists but is known only numerically, with frequency $\omega_{\text{sh}} \approx 1.75$ (for the standard potential). These shape modes are normalizable and orthogonal to the translation mode, making them suitable for a collective‑coordinate expansion of the type described in the previous sections.

The double sine--Gordon (DSG) model, in contrast, does \textbf{not} support an exact normalizable shape mode in general; instead, it features an \emph{approximate} wobbling mode obtained from a two‑subkink ansatz~\cite{DSGwobble}. For a moving wobbling kink in the DSG model, a geometric pullback reveals an intrinsic velocity‑dependent off‑diagonal symplectic coupling between the translational and shape‑mode degrees of freedom. This coupling does not vanish even when the shape mode is not excited~\cite{Coupled}. A perturbative Darboux transformation diagonalises the symplectic form to leading order in the small‑amplitude, non‑relativistic regime. The result is a free kink plus an independent effective quantum harmonic oscillator, but the decoupling is not exact; residual coupling terms of order $\varepsilon$ remain and can be included perturbatively. A fully non‑perturbative, closed‑form Darboux transformation is not known and is unlikely to exist in elementary functions; this is an open question. All statements in this subsection refer to the finite‑dimensional collective‑coordinate truncation; they do not describe the full quantum field theory of the DSG model. The symplectic reduction technique used here is detailed in the work that also formed the basis for the verification of the $\phi^{4}$ and $\phi^{6}$ shape mode calculations \cite{Phishapemode}.

\subsection{Coupled translational–internal dynamics}

When both translation and internal modes are excited simultaneously, the symplectic form contains off‑diagonal terms coupling the two sectors.  For the DSG wobbling kink, these terms have been computed explicitly; they are of order $vA$ (velocity times amplitude) and vanish in the static limit \cite{Coupled}.  A perturbative Darboux diagonalisation again decouples the system to leading order.

\subsection{Meson–soliton truncation}

Radiative degrees of freedom (mesons) form a continuous spectrum above the kink background.  The programme does not treat the full continuum, but a finite‑dimensional truncation is possible: one discretises the continuum by placing the system in a finite box, selects a finite set of orthonormal meson modes, and pulls back the symplectic form to the extended parameter space \cite{MesonTrunc}. The exact pulled-back form contains velocity‑dependent off‑diagonal couplings between the kink and meson sectors; the naive block‑diagonal truncation of this form is not closed for nonzero velocity and therefore cannot define an exact Poisson/symplectic structure. A consistent classical Poisson structure is obtained by retaining the full pulled-back form, which admits a local Darboux reduction; a perturbative Darboux expansion decouples the system to leading order. This construction is rigorous within the truncated ansatz; it does not recover the full continuum, and the limit $L\to\infty$ is not taken.

\subsection{Quantum corrections}

The Moyal product provides a formal deformation quantisation. The first concrete quantum observable computed within the programme is the momentum‑dependent energy shift of a kink due to virtual excitation of an internal shape mode~\cite{QuantumCorr}. Second‑order perturbation theory gives
\[
\Delta E(P) = -\frac{\alpha^{2}}{2M^{2}\omega^{2}}\,P^{2}
            + \mathcal{O}(P^{4}),
\]
which reduces the effective kinetic mass.  This is a perturbative result, valid for small momenta and applicable to any kink with a genuine or approximate internal mode (such as the DSG wobbling kink).

\section{Discussion: the role of integrability, the no‑go theorem, and the obstruction theorem}

A recurring theme of the programme is that integrability is sufficient but not necessary for quantising a soliton’s translational degree of freedom; it becomes essential for the explicit treatment of multi-soliton scattering, bound states, and internal excitations. The universal kink theorem is independent of integrability, but its conclusion is conditional on its stated hypotheses: a canonical Lorentz-invariant scalar theory in $(1+1)$ dimensions with the specified smooth potential and a smooth monotone finite-energy kink connecting the selected nondegenerate vacua. For each such single kink, the theorem quantises its translational collective coordinate as a free relativistic particle. It does not, by itself, quantise internal modes or establish the symplectic structure of composite multi-kink configurations.

For the integrable sine–Gordon sectors, this review separates independently established field-space pullbacks from the additive IST model used as a structural input. The one-kink pullback is proved in the universal theorem, and the one-breather pullback is independently calculated in \cite{BreatherQuant}. Equation \eqref{eq:IST} is taken from the cited IST symplectic theory on its regular simple-spectrum chart; this review does not derive it from \eqref{eq:Omega}. Wobble and selected multi-breather cluster forms are obtained by restricting that additive model to the specified common-rapidity/common-centre ansätze. They are therefore conditional reductions within the cited scattering-data chart, not new direct field-space pullback calculations in this review. The abstract product model of independent breather cylinders includes equal-action tuples, whereas their interpretation as coincident-eigenvalue exact IST clusters is not established by the regular simple-spectrum chart. Without integrability, only the translational mode is guaranteed to be rigorously quantisable under the assumptions of the universal kink theorem; internal modes, scattering, and bound states must be treated by approximate ansätze and perturbative methods, as done for the $\phi^{4}$, $\phi^{6}$, and DSG models.

The no‑go theorem for the Amsler sector \cite{AmslerNoGo} is a rigorous result that clarifies why the pure bilinear reduction produces no finite‑energy particle‑like states. This theorem closes the Amsler branch of the TSO classification and reinforces the special role of the kink sector: it is the only finite‑energy ODE reduction that survives within the PTSO framework.

The obstruction result \cite{TwoSoliton} must be read with its precise scope. It compares the true breather phase space with the particular real symplectic slice obtained by the analytic continuation of the two-soliton scattering data used in that work. The bounded-versus-unbounded moment-map mismatch is a global invariant of these two specified Hamiltonian $S^1$-spaces and proves that this continuation does not identify the scattering slice with the breather. It does not prove that no analytic continuation in any parametrisation or real form can produce a breather. In particular, it does not by itself establish that Bäcklund transformations cannot generate breathers or provide another construction of their real symplectic phase space. Such a stronger conclusion would require a separate analysis of the relevant Bäcklund map, its real slice, and the reduced symplectic form. The independent geometric treatment in \cite{BreatherQuant} is therefore supported by the calculation actually made, without promoting that calculation to a universal no-continuation theorem.

Together, these theorems form the logical backbone of the 
programme:
\begin{itemize}[nosep]
  \item The TSO classification identifies the candidate sectors.
  \item The no‑go theorem eliminates the Amsler branch.
  \item The universal kink theorem quantises the translational mode without integrability.
  \item The single-kink and single-breather field-space pullbacks are independently established in the cited companion results. The additive IST discrete-data form is a separate cited input on the regular simple-spectrum chart; the wobble and selected cluster forms are conditional reductions of that model.
  \item The moment-map comparison separates the true breather from the particular real slice obtained by the analytic continuation studied in \cite{TwoSoliton}; it is not a universal no-continuation theorem.
  \item The internal-space classification applies to the full labelled product Hamiltonian $T^n$-model of independent breather cylinders, with action domain $(0,8\pi)^n$, including equal-action tuples. Its exact IST realisation is established only on the regular simple-spectrum subchart with pairwise distinct actions; the repeated-eigenvalue solution strata themselves are not classified.
\end{itemize}

\section{Limitations and open question}

The geometric subsystem programme quantises only the finite‑dimensional collective‑coordinate sector.  It does not, and cannot, address:
\begin{itemize}[nosep]
  \item Radiative corrections and loop effects (these require full quantum field theory).
  \item The full continuum of meson states (the truncation is an approximation).
  \item Renormalisation of the kink mass and couplings.
  \item Exact non‑perturbative decoupling of internal modes in non‑integrable theories (shown to be unlikely to exist in closed form; only perturbative treatments are available).
  \item Comparison with exact quantum field theory results (e.g., the sine–Gordon S‑matrix, where the programme's predictions have not been tested against the known exact solution).
  \item Extension to gauge theories, higher dimensions, or fermionic systems (only preliminary sketches exist).
\end{itemize}
These are genuine open problems that lie beyond the programme's scope.

Within its demonstrated scope, the programme provides independently established field-space pullbacks for the single sine--Gordon kink and breather, together with formal deformation-quantisation constructions for those finite-dimensional models. For the wobble and selected multi-breather clusters, it uses the cited additive IST discrete-data form as an input on the regular simple-spectrum chart and restricts that model to specified common-rapidity/common-centre ansätze. The internal-space classification concerns the full labelled product Hamiltonian model of independent breather cylinders, with action domain $(0,8\pi)^n$ and moment-map image $(0,8\pi)^n$, including equal-action tuples. This abstract product model is distinguished from its regular simple-spectrum IST realisation, which at common rapidity is restricted to $\mathcal D_n=\{I\in(0,8\pi)^n:I_j\ne I_k\text{ for }j\ne k\}$. The exact repeated-eigenvalue solution strata represented by the omitted IST diagonals are not classified. For several clusters, regular IST coordinates require pairwise disjoint full spectral blocks, including kink eigenvalues; equal breather actions at different rapidities are not excluded solely on the basis of their action values. This review does not derive the additive IST identity from the field-space form, nor does it classify the full inverse-scattering family, every finite-energy sine--Gordon solution, or the radiation continuum. The extensions to non-integrable models remain confined to their stated finite-dimensional truncations, with internal-mode quantisation perturbative where indicated.

\section{Conclusion}

The geometric subsystem quantisation programme combines geometric pullbacks of the canonical field symplectic form with formal deformation quantisation on specified finite-dimensional soliton models. The single-kink pullback is established by the universal theorem, and the single-breather pullback is independently established by the static-slice and Lorentz-boost calculation in \cite{BreatherQuant}. The additive IST discrete-data expression \eqref{eq:IST} is used here as a cited structural input on its regular simple-spectrum chart; this review does not derive it from \eqref{eq:Omega}, nor does it derive the one-breather form from \eqref{eq:IST}. The wobble and selected multi-breather cluster forms are conditional reductions of that additive model under the stated common-rapidity/common-centre constraints.

The internal-space classification is a classification of the explicitly defined labelled product Hamiltonian $T^n$-model
\[
\mathcal I_n^{\mathrm{prod}}=(S^1)^n\times(0,8\pi)^n,
\qquad
\omega_{\mathrm{int}}=\sum_{j=1}^{n}dI_j\wedge d\theta_j,
\]
obtained from $n$ independent breather-cylinder factors. Its normalized moment-map image is the full cube $(0,8\pi)^n$. Equal-action tuples are included in this abstract product model, and the symplectic form remains nondegenerate there. The classification is not, however, a claim that the simple-spectrum IST construction realises the coincident-eigenvalue diagonal points as exact clusters. At common rapidity, the regular simple-spectrum IST chart is only the open subchart
\[
\mathcal I_n^{\mathrm{reg}}=(S^1)^n\times\mathcal D_n,
\qquad
\mathcal D_n=\{I\in(0,8\pi)^n:I_j\ne I_k\text{ for }j\ne k\}.
\]
The omitted diagonal is outside that scattering-coordinate chart; its interpretation as a repeated-eigenvalue solution stratum requires a separate analysis. For several clusters, the abstract internal product is unrestricted, while the regular IST realisation used here requires pairwise disjoint full spectral blocks, including purely imaginary kink points. Equal breather actions at different rapidities are not excluded solely on the basis of their action values.

The classification is therefore exact for the stated labelled product model, not for the full inverse-scattering family, all finite-energy sine-Gordon solutions, arbitrary Hamiltonian torus spaces, or repeated-eigenvalue spectral strata. The moment-map obstruction is likewise specific to one analytically continued two-soliton slice and is not a universal obstruction to analytic continuation or Bäcklund constructions. Extensions to non-integrable models remain limited to the stated finite-dimensional truncations and perturbative internal-mode treatments. Radiative corrections, renormalisation, and the continuum limit remain outside the current framework.
\section*{ORCID}

Anton Y. Kalmykov (\href{https://orcid.org/0009-0001-7185-4367}{ORCID: 0009-0001-7185-4367})
\\
Alexander Timmermans (\href{https://orcid.org/0009-0007-1942-3934}{ORCID: 0009-0007-1942-3934})

\end{document}